\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A counterexample to the last conjecture of Hutchinson and Lai on Spearman's rho and Kendall's tau}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathrm P}
\newcommand{\EE}{\mathrm E}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Spearman's rho and Kendall's tau]{A counterexample to the last conjecture of Hutchinson and Lai on Spearman's rho and Kendall's tau}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In 1990 Hutchinson and Lai conjectured three inequalities between Spearman's $\rho$ and Kendall's $\tau$ for pairs of
continuous random variables that are stochastically increasing in each other. Two of them are known to fail, one by an
exercise in Nelsen's book, the other by a result of Munroe, Ransford and Genest (2010), who left the last one open:
$\rho\le2\tau-\tau^2$. We show that it is false as well. A distribution on the unit square with constant density on each of
nine rectangles satisfies the assumptions and has $\tau=9899/20000$ and $\rho=59637/80000$, which is larger than
$2\tau-\tau^2$ by $0.0005$. This can be checked by hand. The inequality fails for every $\tau$ in $[0.993,1)$, and for
every integer $N\ge2$ it fails for all $\tau$ in an interval with right end $1-1/N$. In the other direction we prove
$\rho\le3\tau-2\tau^{3/2}$ if one of the variables is stochastically increasing in the other. For $0\le\tau<1$ this is
smaller than the largest $\rho$ of arbitrary pairs with the same $\tau$, but for $0<\tau<1$ it is not the best
possible bound. The best bound is not known.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The conjecture}

Let $X$ and $Y$ be random variables with continuous distribution functions $F$ and $G$. Then $U=F(X)$ and $V=G(Y)$ are
uniformly distributed on $[0,1]$. The distribution function $C(u,v)=\PP(U\le u,\,V\le v)$ of the pair $(U,V)$ is called
the \emph{copula} of $X$ and $Y$. Spearman's $\rho$ and Kendall's $\tau$ are defined by
\begin{equation}\label{eq:def}
  \rho=12\,\EE(UV)-3,\qquad \tau=4\,\EE\,C(U,V)-1.
\end{equation}
The meaning of $\tau$ is simple. Let $(U',V')$ be an independent copy of $(U,V)$. Two points of the plane are called
\emph{concordant} if one of them lies to the right of the other and above it, and \emph{discordant} if one of them lies
to the right of the other and below it. For given $(U,V)$ the probability that $U'<U$ and $V'<V$ is $C(U,V)$. So the two points
are concordant with probability $2\,\EE\,C(U,V)$, and
\begin{equation}\label{eq:sign}
  \tau=\PP\bigl((U-U')(V-V')>0\bigr)-\PP\bigl((U-U')(V-V')<0\bigr)
\end{equation}
is the probability that they are concordant minus the probability that they are discordant.

We say that $Y$ is \emph{stochastically increasing in} $X$ if for every real number $y$ the conditional probability
$\PP(Y>y\mid X=t)$ is a nondecreasing function of $t$. The pair $(X,Y)$ is called \emph{stochastically increasing} if $Y$ is
stochastically increasing in $X$ and $X$ is stochastically increasing in $Y$. This is the definition in
\cite[p.~305]{MRG}, and the notion goes back to Lehmann \cite{Lehmann}. In terms of $U$ and $V$, the variable $Y$ is
stochastically increasing in $X$ if and only if $\PP(V\le v\mid U=u)$ is a nonincreasing function of $u$ for every
$v\in[0,1]$. So everything in this paper depends only on the copula, and from now on we speak about $U$, $V$ and $C$.
(Conditional probabilities are defined up to null sets. We require that they can be chosen in this way.)

In their book of 1990 Hutchinson and Lai \cite{HL} tested many families of distributions and conjectured that every
stochastically increasing pair satisfies
\begin{equation}\label{eq:HL}
  -1+\sqrt{1+3\tau}\ \le\ \rho\ \le\ \min\bigl(\tfrac32\tau,\;2\tau-\tau^2\bigr).
\end{equation}
The book was not available to us. We quote the conjecture from Munroe, Ransford and Genest \cite[(1)]{MRG}. The minimum in
\eqref{eq:HL} is $\frac32\tau$ for $0\le\tau\le\frac12$ and $2\tau-\tau^2$ for $\frac12\le\tau\le1$.

\subsection{What was known}

The relation between the two coefficients has been studied since the work of Daniels \cite{Daniels} and of Durbin and
Stuart \cite{DurbinStuart}. For arbitrary pairs the latter proved
\begin{equation}\label{eq:DS}
  1-\rho\ge\tfrac12(1-\tau)^2 .
\end{equation}
Schreyer, Paulin and Trutschnig \cite{SPT} found the exact set of all points $(\tau,\rho)$ that occur, and raised the same
question for classes of copulas \cite[Section~6]{SPT}. We know of no answer for stochastically increasing pairs. Cap\'era\`a and
Genest \cite{CG} proved $\rho\ge\tau\ge0$ under a condition that is weaker than stochastic increase.

Two of the three inequalities in \eqref{eq:HL} are known to be false. An exercise in Nelsen's book
\cite[Exercise 5.36]{Nelsen} has an example with $\rho>\frac32\tau$, see \cite[p.~306]{MRG}. Munroe, Ransford and Genest
\cite{MRG} refuted the lower bound, with the copulas $\min(u,v,uv+\theta)$ for very small $\theta>0$. They guessed that an
equally delicate argument may be needed to prove or disprove the last conjecture \cite[p.~306, p.~309]{MRG}, namely that
\begin{equation}\label{eq:last}
  \rho\le2\tau-\tau^2
\end{equation}
for all stochastically increasing pairs. Eriksson \cite{ErA} proved in December 2026 that all three inequalities in \eqref{eq:HL}
are true if $X$ and $Y$ are two order statistics of the same sample, and found the best lower bound
$\rho\ge1-(1-\tau)^{3/2}$ for pairs with positive likelihood ratio dependence, a condition that is stronger than stochastic
increase. For stochastically increasing pairs that preprint leaves \eqref{eq:last} open.

For extreme value copulas, which are stochastically increasing, H\"urlimann \cite{H1} published a proof of \eqref{eq:HL}. Mroz
and Trutschnig \cite[p.~2]{MT} could not follow one step of this proof. They proved in another way that these copulas satisfy
$\rho\ge3\tau/(2+\tau)$, which is stronger than the lower bound in \eqref{eq:HL}. Extreme value copulas with $\rho>\frac32\tau$
were found in December 2026, first in the project trureturing \cite{Tru} and later by Ma and Zhang \cite{MZ}. Eriksson
\cite{ErB} determined the exact set of all points $(\tau,\rho)$ for extreme value copulas. When $\tau$ tends to $0$, the largest
$\rho$ is $\frac32\tau+\frac3{16}\tau^2$ up to terms of smaller order.

The first doubt about \eqref{eq:last} was raised by H\"urlimann as well: Section~5 of the preprint \cite{H2} of 2004 reports a
numerical counterexample, an Archimax copula for which an approximation on a grid gives $\tau=0.97836$ and
$\rho=0.99961>0.99953=2\tau-\tau^2$. This copula satisfies $C(u^s,v^s)=C(u,v)^s$ for all $s>0$, so it is itself an extreme value
copula, and the formulas for this class give $\rho=0.99930$ for this $\tau$, in agreement with \eqref{eq:last}; see
Section~\ref{sec:programs}. The summary of the published version \cite{H3} speaks of numerical evidence for the validity of the
conjecture.

\subsection{Results}

Note that \eqref{eq:last} is the same as $1-\rho\ge(1-\tau)^2$.

\begin{theorem}\label{thm:main}
Inequality \eqref{eq:last} is false for stochastically increasing pairs. There is a stochastically increasing pair with
$\rho>2\tau-\tau^2$
\begin{enumerate}
\item[(a)] for $\tau=\frac{9899}{20000}=0.49495$, with $\rho=\frac{59637}{80000}=0.7454625$, while
$2\tau-\tau^2=0.7449244975$;
\item[(b)] for $\tau=\frac{29899}{45000}=0.66442\dots$, with $\rho=\frac{79879}{90000}=0.88754\dots$, while
$2\tau-\tau^2=0.88738\dots$;
\item[(c)] for every $\tau$ with $1-\frac1N-\frac1{18N^2}\le\tau<1-\frac1N$, where $N\ge2$ is any integer;
\item[(d)] for every $\tau$ with $0.993\le\tau<1$.
\end{enumerate}
\end{theorem}

In (a) we have $\tau<\frac12$, and $\rho$ is larger than both $2\tau-\tau^2$ and $\frac32\tau=0.742425$. In (b) the number
$2\tau-\tau^2$ is the smaller one of the two upper bounds in \eqref{eq:HL}, so there the conjecture fails because of the part
that was open.

\begin{theorem}\label{thm:bound}
Let $V$ be stochastically increasing in $U$. Then $\tau\ge0$ and
\begin{equation}\label{eq:bound}
  \rho\le3\tau-2\tau^{3/2}.
\end{equation}
For $0<\tau<1$ this is not the best possible bound: for given $\tau$ there is a largest value of $\rho$ among all such
pairs, and it is smaller than $3\tau-2\tau^{3/2}$.
\end{theorem}

With $1-3\tau+2\tau^{3/2}=(1-\sqrt\tau)^2(1+2\sqrt\tau)$ the bound can also be written as
\begin{equation}\label{eq:factor}
  1-\rho\ \ge\ \frac{1+2\sqrt\tau}{(1+\sqrt\tau)^2}\,(1-\tau)^2 .
\end{equation}
The factor is $1-\bigl(\sqrt\tau/(1+\sqrt\tau)\bigr)^2$. It decreases from $1$ at $\tau=0$ to $\frac34$ at $\tau=1$. So the
inequality $1-\rho\ge c\,(1-\tau)^2$ is true with $c=\frac12$ for arbitrary pairs, by \eqref{eq:DS}, and with $c=\frac34$ for
stochastically increasing pairs. The conjecture asked for $c=1$. By Theorem~\ref{thm:main}(a) the best constant $c$ for
stochastically increasing pairs is less than $0.998$, and in Section~\ref{sec:questions} we show that it is less than $0.991$.

\subsection{Where the examples come from}

Let $(U,V)$ be uniformly distributed on the union of $N$ equal squares along the diagonal of the unit square. This pair is
stochastically increasing, $\tau=1-1/N$ and $\rho=1-1/N^2$, so that equality holds in \eqref{eq:last}. We change this
distribution a little for $N=2$. Some mass is moved from the first square and from the corner of the second square next to it
into two thin rectangles beside the diagonal, see Figure~\ref{fig:example}. This does not destroy the stochastic increase as long
as the mass is small, and if the rectangles are thin enough, it makes $\rho-(2\tau-\tau^2)$ positive.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=4.6]
\fill[gray!50] (0,0) rectangle (0.5,0.5);
\fill[gray!50] (0.5,0.5) rectangle (1,1);
\draw (0,0) rectangle (1,1);
\draw (0.5,0) -- (0.5,1);
\draw (0,0.5) -- (1,0.5);
\node[below] at (0.5,0) {$\frac12$};
\node[left] at (0,0.5) {$\frac12$};
\begin{scope}[shift={(1.45,0)}]
\fill[gray!50] (0,0) rectangle (0.5,0.5);
\fill[gray!12] (0,0.5) rectangle (0.5,0.55);
\fill[gray!12] (0.5,0) rectangle (0.55,0.5);
\fill[gray!50] (0.55,0.5) rectangle (1,1);
\fill[gray!50] (0.5,0.55) rectangle (0.55,1);
\draw (0,0) rectangle (1,1);
\draw (0.5,0) -- (0.5,1);
\draw (0.55,0) -- (0.55,1);
\draw (0,0.5) -- (1,0.5);
\draw (0,0.55) -- (1,0.55);
\node[below] at (0.46,0) {$\frac12$};
\node[below] at (0.6,0) {$\frac{11}{20}$};
\node[left] at (0,0.46) {$\frac12$};
\node[left] at (0,0.6) {$\frac{11}{20}$};
\end{scope}
\end{tikzpicture}
\caption{Two equal squares, where \eqref{eq:last} is an equality, and the example in Theorem~\ref{thm:main}(a). The
density is about $2$ in the dark cells, $\frac15$ in the two light cells beside the diagonal, and $0$ in the white cells.}
\label{fig:example}
\end{figure}

Section~\ref{sec:tables} contains two lemmas about such distributions. We prove Theorem~\ref{thm:main}(a) and (b) in
Section~\ref{sec:examples}, parts (c) and (d) in Section~\ref{sec:family}, and Theorem~\ref{thm:bound} in Section~\ref{sec:bound},
where we also compare it with other bounds. Section~\ref{sec:questions} has examples with a larger violation and some questions.
Section~\ref{sec:programs} describes two programs that check the results.

\section{Tables and ordinal sums}\label{sec:tables}

Let $p=(p_{ij})$ be a matrix with nonnegative entries that add up to $1$, and suppose that all row sums $r_i$ and all column
sums $c_j$ are positive. We divide $[0,1]$ from left to right into intervals $I_1,I_2,\dots$ of lengths $r_1,r_2,\dots$, and a
second time into intervals $J_1,J_2,\dots$ of lengths $c_1,c_2,\dots$. Let $(U,V)$ lie in the cell $I_i\times J_j$ with
probability $p_{ij}$, and let it be uniformly distributed inside this cell. Then $U$ lies in $I_i$ with probability $r_i$ and is
uniformly distributed there. So $U$ is uniformly distributed on $[0,1]$, and the same is true for $V$. We call the
distribution function of $(U,V)$ the \emph{copula of the table} $p$. Such copulas are also known as checkerboard copulas. For the
table with one cell $U$ and $V$ are independent.

\begin{lemma}\label{lem:table}
Let $x_i$ and $y_j$ be the midpoints of $I_i$ and $J_j$. The copula of the table $p$ has the following properties.
\begin{enumerate}
\item[(a)] $\rho=12\sum_{i,j}p_{ij}x_iy_j-3$.
\item[(b)] $\tau=2(K-D)$, where $K$ is the sum of $p_{ij}p_{kl}$ over all $i<k$ and $j<l$, and $D$ is the sum of $p_{ij}p_{kl}$
over all $i<k$ and $j>l$.
\item[(c)] $V$ is stochastically increasing in $U$ if and only if for every $j$ the numbers $(p_{i1}+\dots+p_{ij})/r_i$ do not
increase with $i$. For $U$ and $V$ exchanged the same is true with rows and columns exchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Inside a cell $U$ and $V$ are independent and have the means $x_i$ and $y_j$.

(b) Let $(U,V)$ and its independent copy $(U',V')$ lie in the cells $I_i\times J_j$ and $I_k\times J_l$. If $i=k$, then under this
condition $U-U'$ is symmetric about $0$ and independent of $V-V'$, so the two points are concordant or discordant with equal
probabilities. The same is true if $j=l$. If $i\ne k$ and $j\ne l$, then the points are concordant if $(i-k)(j-l)>0$ and
discordant if $(i-k)(j-l)<0$. In $K$ and $D$ every unordered pair of cells is counted once. So \eqref{eq:sign} gives
$\tau=2K-2D$.

(c) For $u$ in the interior of $I_i$ the conditional distribution of $V$ given $U=u$ does not depend on $u$. Its distribution
function is linear on every $J_j$ and has the value $(p_{i1}+\dots+p_{ij})/r_i$ at the right end of $J_j$. Hence these functions
are ordered on all of $[0,1]$ if and only if they are ordered at these ends.
\end{proof}

Now let $C_1,\dots,C_n$ be copulas with the values $\tau_k$ and $\rho_k$, and let $w_1,\dots,w_n$ be positive numbers with sum
$1$. We divide $[0,1]$ from left to right into intervals $L_1,\dots,L_n$ with these lengths. With probability $w_k$ we take a
random pair with copula $C_k$ and scale it to a point $(U,V)$ of the square $L_k\times L_k$. The distribution function of $(U,V)$ is
again a copula. It is called the \emph{ordinal sum} of $C_1,\dots,C_n$ with the \emph{weights} $w_1,\dots,w_n$. The ordinal sum
of the copulas of tables $p^{(k)}$ is the copula of the table that has the blocks $w_kp^{(k)}$ along the diagonal and is $0$
elsewhere.

\begin{lemma}\label{lem:sum}
For the ordinal sum we have
\[
  1-\tau=\sum_{k=1}^nw_k^2(1-\tau_k),\qquad 1-\rho=\sum_{k=1}^nw_k^3(1-\rho_k).
\]
If $V$ is stochastically increasing in $U$ for every $C_k$, then the same is true for the ordinal sum. This also holds with $U$
and $V$ exchanged.
\end{lemma}

Both formulas are known, see Kokol Bukov\v{s}ek, Lazi\'c, Moj\v{s}kerc and Stopar \cite[Propositions~3.1 and~3.2]{KLMS}, who note
that the one for $\rho$ had appeared before without a proof. We include a short proof.

\begin{proof}
Two independent points lie in the same square $L_k\times L_k$ with probability $w_k^2$. If they lie in different squares, they are
concordant. So $\tau=1-\sum w_k^2+\sum w_k^2\tau_k$. For $\rho$ we use
\[
  1-\rho=6\,\EE(U-V)^2,
\]
which follows from \eqref{eq:def} and $\EE U^2=\EE V^2=\frac13$. In the square $L_k\times L_k$ the difference $U-V$ is $w_k$ times
the difference for $C_k$, so $1-\rho=\sum w_k\cdot w_k^2(1-\rho_k)$.

Now fix $v$ in the interior of $L_l$. The probability $\PP(V\le v\mid U=u)$ is $1$ for $u\in L_k$ with $k<l$, it is $0$ for
$u\in L_k$ with $k>l$, and for $u\in L_l$ it is a nonincreasing function of $u$ with values in $[0,1]$ by the assumption about
$C_l$. So it is a nonincreasing function of $u\in[0,1]$. For the ends of the intervals the claim follows by continuity in $v$ from
the right.
\end{proof}

For independent $U$ and $V$ we have $\tau=\rho=0$. So an ordinal sum of independence copulas has $1-\tau=\sum w_k^2$ and
$1-\rho=\sum w_k^3$, and since $\bigl(\sum w_k^2\bigr)^2\le\sum w_k\sum w_k^3$, it satisfies \eqref{eq:last}. Equality holds if and
only if all weights are equal.

\section{Two examples}\label{sec:examples}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Let $C$ be the copula of the table
\[
  P_1=\frac1{200}\begin{pmatrix}99&1&0\\1&0&9\\0&9&81\end{pmatrix}.
\]
The row sums and the column sums are $\frac{100}{200}$, $\frac{10}{200}$, $\frac{90}{200}$. So $[0,1]$ is divided at
$\frac12$ and $\frac{11}{20}$.

\emph{Stochastic increase.} The numbers in Lemma~\ref{lem:table}(c) are $\frac{99}{100},\frac1{10},0$ for $j=1$, then
$1,\frac1{10},\frac1{10}$ for $j=2$, and $1,1,1$ for $j=3$. They do not increase. The matrix is symmetric, so the same is true
with rows and columns exchanged.

\emph{Kendall's $\tau$.} We have
\[
  200^2K=99(0+9+9+81)+1(9+81)+1(9+81)=9981,\qquad 200^2D=1\cdot1+9\cdot9=82,
\]
and $\tau=2(9981-82)/200^2=9899/20000$.

\emph{Spearman's $\rho$.} The midpoints of the three intervals are $\frac{10}{40}$, $\frac{21}{40}$ and $\frac{31}{40}$. So
\[
  \sum p_{ij}x_ix_j=\frac{99\cdot10^2+2\cdot1\cdot10\cdot21+2\cdot9\cdot21\cdot31+81\cdot31^2}{200\cdot40^2}=\frac{99879}{320000}
\]
and $\rho=12\cdot99879/320000-3=59637/80000$.

\emph{Comparison.} $1-\rho=20363/80000=0.2545375$, and $(1-\tau)^2=(10101/20000)^2=0.25507\dots$ is larger. The exact
difference is
\[
  \rho-(2\tau-\tau^2)=(1-\tau)^2-(1-\rho)=\frac{215201}{400000000}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Now let $C$ be the copula of the table
\[
  P_2=\frac1{300}\begin{pmatrix}99&1&0&0\\1&0&9&0\\0&9&81&0\\0&0&0&100\end{pmatrix}.
\]
It is the ordinal sum of the copula of $P_1$ and of the independence copula with the weights $\frac23$ and $\frac13$. Row and
column sums are $\frac{100}{300}$, $\frac{10}{300}$, $\frac{90}{300}$, $\frac{100}{300}$. The numbers in
Lemma~\ref{lem:table}(c) are $\frac{99}{100},\frac1{10},0,0$ for $j=1$, then $1,\frac1{10},\frac1{10},0$ for $j=2$, and
$1,1,1,0$ for $j=3$. The matrix is symmetric. So the pair is stochastically increasing. Moreover
\begin{gather*}
  300^2K=99\cdot199+1\cdot190+1\cdot190+9\cdot100+9\cdot100+81\cdot100=29981,\\
  300^2D=1\cdot1+9\cdot9=82,\qquad\tau=\frac{2(29981-82)}{300^2}=\frac{29899}{45000}.
\end{gather*}
The midpoints are $\frac{10}{60}$, $\frac{21}{60}$, $\frac{31}{60}$ and $\frac{50}{60}$. So
\[
  \sum p_{ij}x_ix_j=\frac{99\cdot10^2+2\cdot1\cdot10\cdot21+2\cdot9\cdot21\cdot31+81\cdot31^2+100\cdot50^2}{300\cdot60^2}
  =\frac{349879}{1080000}
\]
and $\rho=12\cdot349879/1080000-3=79879/90000$. Finally
\[
  1-\rho=\frac{10121}{90000}=0.11245\dots<0.11261\dots=\Bigl(\frac{15101}{45000}\Bigr)^2=(1-\tau)^2,
\]
and the exact difference is $317701/2025000000$. The values of $\tau$ and $\rho$ also follow from (a) and
Lemma~\ref{lem:sum}.
\end{proof}

\begin{remark}
The violation is strict, so it survives small changes. For example, let $C'(u,v)=uv+\frac12uv(1-u)(1-v)$. This is a copula with
density $1+\frac12(1-2u)(1-2v)\ge\frac12$, and the derivative $v+\frac12v(1-v)(1-2u)$ with respect to $u$ is strictly decreasing
in $u$ for $0<v<1$. So for $0<\varepsilon<1$ the mixture $(1-\varepsilon)C+\varepsilon C'$ of the copula $C$ in (a) with $C'$ has a
positive density, and the monotonicity in the definition of stochastic increase is strict, in both directions. The values of
$\tau$ and $\rho$ are polynomials in $\varepsilon$, so $\rho>2\tau-\tau^2$ remains true for small $\varepsilon$.
\end{remark}

\begin{remark}
A table with only two rows never gives a counterexample. For every such table $\rho=\frac32\tau$ and $\tau\le\frac12$, and then
\eqref{eq:last} holds if $\tau\ge0$. This follows from Lemma~\ref{lem:kernel}(b) below, whose proof does not use the stochastic
increase: the function $s(u,u')$ is a constant $s_0\le1$ for $u<r_1<u'$ and $0$ for the other pairs $u<u'$, so that
$\tau=2r_1(1-r_1)s_0$ and $\rho=3r_1(1-r_1)s_0$.
\end{remark}

\section{A family of tables, and values of \texorpdfstring{$\tau$}{tau} near 1}\label{sec:family}

For $0<h<\frac12$ and $0\le t\le2h^2$ let
\[
  T(h,t)=\begin{pmatrix}\frac12-t&t&0\\ t&2h^2-t&h-2h^2\\ 0&h-2h^2&2\bigl(\frac12-h\bigr)^2\end{pmatrix}.
\]
The entries are nonnegative, and the row sums and the column sums are $\frac12$, $h$ and $\frac12-h$. We have
$P_1=T\bigl(\frac1{20},\frac1{200}\bigr)$. For $t=0$ the copula of the table is the ordinal sum of two independence copulas with
weights $\frac12$.

\begin{lemma}\label{lem:family}
Let $0<h<\frac12$ and $0\le t\le2h^2$. The copula of $T(h,t)$ has the following properties.
\begin{enumerate}
\item[(a)] It is stochastically increasing if and only if $t\le h/(1+2h)$. If $h\le\frac14(\sqrt5-1)=0.309\dots$, then this holds for
all $t\le2h^2$.
\item[(b)] $\tau=\frac12-(1+4h^2)t$ and $\rho=\frac34-\frac34(1+2h)^2t$.
\item[(c)] $\rho-(2\tau-\tau^2)=\bigl(\frac14-3h+h^2\bigr)t+(1+4h^2)^2t^2$. This is positive for all $t$ with $0<t\le2h^2$ if
$h\le\frac12(3-2\sqrt2)=0.0857\dots$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The matrix is symmetric, so it is enough to consider one direction. The numbers in Lemma~\ref{lem:table}(c) are $1-2t$,
$t/h$, $0$ for $j=1$ and $1$, $2h$, $2h$ for $j=2$, because $h-2h^2=2h(\frac12-h)$. So the condition is $t/h\le1-2t$, that is
$t\le h/(1+2h)$. It holds for $t=2h^2$ if and only if $2h(1+2h)\le1$, and this means $h\le\frac14(\sqrt5-1)$.

(b) The cells $(1,1)$, $(1,2)$ and $(2,1)$ together have the mass $\frac12+t$. So the four cells $(2,2)$, $(2,3)$, $(3,2)$ and
$(3,3)$ together have the mass $\frac12-t$. The sum of the third row and that of the third column are $\frac12-h$. Hence
\begin{align*}
  K&=\bigl(\tfrac12-t\bigr)^2+2t\bigl(\tfrac12-h\bigr)+(2h^2-t)\cdot2\bigl(\tfrac12-h\bigr)^2,\\
  D&=t^2+(h-2h^2)^2=t^2+4h^2\bigl(\tfrac12-h\bigr)^2 .
\end{align*}
This gives $K-D=\frac14-2ht-2t(\frac12-h)^2=\frac14-\frac12t-2h^2t$, and $\tau=2(K-D)$. For $t=0$ we have $\rho=\frac34$ by
Lemma~\ref{lem:sum}. The table $T(h,t)$ differs from $T(h,0)$ by $-t$ in the cells $(1,1)$, $(2,2)$ and by $t$ in the cells
$(1,2)$, $(2,1)$. This changes the sum in Lemma~\ref{lem:table}(a) by $-t(x_2-x_1)^2$, where
$x_2-x_1=\frac{1+h}2-\frac14=\frac{1+2h}4$. So $\rho=\frac34-12t\cdot\frac1{16}(1+2h)^2$.

(c) From (b) we get
\begin{align*}
  (1-\tau)^2-(1-\rho)&=\bigl(\tfrac12+(1+4h^2)t\bigr)^2-\tfrac14-\tfrac34(1+2h)^2t\\
  &=\bigl((1+4h^2)-\tfrac34(1+2h)^2\bigr)t+(1+4h^2)^2t^2,
\end{align*}
and $(1+4h^2)-\frac34(1+4h+4h^2)=\frac14-3h+h^2$. The smaller zero of $\frac14-3h+h^2$ is $\frac12(3-2\sqrt2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
Let $N\ge2$ and $0<t\le\frac1{72}$. We take the ordinal sum of the copula of $T(\frac1{12},t)$ with weight $\frac2N$ and of $N-2$
independence copulas with weight $\frac1N$ each. It is stochastically increasing by Lemmas~\ref{lem:family}(a)
and~\ref{lem:sum}. The copula of $T(\frac1{12},t)$ has $1-\tau=\frac12+\frac{37}{36}t$ and
$1-\rho=\frac14+\frac{49}{48}t$. So for the ordinal sum
\begin{align*}
  1-\tau&=\frac4{N^2}\Bigl(\frac12+\frac{37}{36}t\Bigr)+\frac{N-2}{N^2}=\frac1N+\frac{37t}{9N^2},\\
  1-\rho&=\frac8{N^3}\Bigl(\frac14+\frac{49}{48}t\Bigr)+\frac{N-2}{N^3}=\frac1{N^2}+\frac{49t}{6N^3},
\end{align*}
and
\[
  \rho-(2\tau-\tau^2)=(1-\tau)^2-(1-\rho)=\Bigl(\frac{74}9-\frac{49}6\Bigr)\frac t{N^3}+\Bigl(\frac{37t}{9N^2}\Bigr)^2
  =\frac t{18N^3}+\Bigl(\frac{37t}{9N^2}\Bigr)^2>0 .
\]
When $t$ runs through the interval $(0,\frac1{72}]$, $\tau$ takes all values from $1-\frac1N-\frac{37}{648N^2}$ to $1-\frac1N$,
the first one included and the last one excluded. Since $\frac{37}{648}>\frac1{18}$, these are all values in (c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(d)]
Let $\alpha=\frac{10101}{20000}$ and $\beta=\frac{20363}{80000}$ be the values of $1-\tau$ and $1-\rho$ for the copula of $P_1$,
and let
\[
  \varepsilon=1-\frac\beta{\alpha^2}=\frac{215201}{102030201}>0.0021 .
\]
Let $n\ge71$ be an integer and $0\le x\le1$. We take $n$ copies of the copula of $P_1$ with weight $\frac1{n+x}$ and, if $x>0$, one
more copy with weight $\frac x{n+x}$. Their ordinal sum is stochastically increasing, and by Lemma~\ref{lem:sum} it has
\begin{equation}\label{eq:copies}
  1-\tau=\alpha\,\frac{n+x^2}{(n+x)^2},\qquad 1-\rho=\beta\,\frac{n+x^3}{(n+x)^3}.
\end{equation}
So $1-\rho<(1-\tau)^2$ is the same as
\[
  (1-\varepsilon)\,Q<(n+x^2)^2\qquad\text{with}\quad Q=(n+x^3)(n+x).
\]
Expanding the products we see that $(n+x^2)^2=Q-nx(1-x)^2$. So we have to show that
\begin{equation}\label{eq:toshow}
  nx(1-x)^2<\varepsilon Q .
\end{equation}
Now $\frac4{27}-x(1-x)^2=\frac1{27}(3x-1)^2(4-3x)\ge0$ and $Q\ge n^2$. So \eqref{eq:toshow} holds if $\varepsilon n>\frac4{27}$, and
this is true because $\varepsilon n>0.0021\cdot71=0.1491>0.1482>\frac4{27}$.

It remains to see which values $\tau$ takes. For fixed $n$ the number $1-\tau$ in \eqref{eq:copies} is a continuous function of
$x$. Its value is $\frac\alpha n$ for $x=0$ and $\frac\alpha{n+1}$ for $x=1$. So it takes all values between these two. Together, for
all $n\ge71$, we get all values of $1-\tau$ in the interval $(0,\frac\alpha{71}]$. Since $\frac\alpha{71}=0.00711\dots>0.007$, this
proves (d).
\end{proof}

\section{An upper bound}\label{sec:bound}

In this section $V$ is stochastically increasing in $U$. We do not assume the other direction. Let
$F_u(v)=\PP(V\le v\mid U=u)$. For every $v$ this is a nonincreasing function of $u$. For $0<u<u'<1$ let
\[
  s(u,u')=\PP(Z<Z')-\PP(Z>Z'),
\]
where $Z$ and $Z'$ are independent random variables with the distribution functions $F_u$ and $F_{u'}$. We put
$\Delta=\{(u,u'):0<u<u'<1\}$.

\begin{lemma}\label{lem:kernel}
\begin{enumerate}
\item[(a)] $0\le s(u,u')\le1$ for all $(u,u')\in\Delta$.
\item[(b)] We have
\[
  \tau=2\iint_\Delta s(u,u')\,du\,du',\qquad\rho=6\iint_\Delta(u'-u)\,s(u,u')\,du\,du'.
\]
\item[(c)] $s(u,u')\ge\frac12\bigl(F_u(c)-F_{u'}(c)\bigr)^2$ for all $(u,u')\in\Delta$ and all $c\in[0,1]$. In particular,
$s(u,u')=0$ implies $F_u=F_{u'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (c). We write $F=F_u$ and $G=F_{u'}$. Then $G\le F$. Let
\[
  g(z)=\PP(Z<z)-\PP(Z>z)=F(z-)+F(z)-1,
\]
where $F(z-)$ is the limit from the left. This is a nondecreasing function. Let $W$ be uniformly distributed on $(0,1)$, and let
$Z_1$ and $Z_2$ be the smallest numbers with $F(Z_1)\ge W$ and $G(Z_2)\ge W$. They have the distribution functions $F$ and $G$, and
$Z_1\le Z_2$ because $G\le F$. So $s(u,u')=\EE\,g(Z_2)$. Moreover $\EE\,g(Z_1)=0$, because this is $\PP(Z<Z_1)-\PP(Z>Z_1)$ for two
independent variables with the same distribution, if we choose $Z$ independent of $W$. Hence
\[
  s(u,u')=\EE\bigl(g(Z_2)-g(Z_1)\bigr)\ge0,
\]
and $s(u,u')\le1$ is clear. Now let $G(c)<W<F(c)$. Then $Z_1\le c<Z_2$. So $F(Z_2)\ge F(Z_2-)\ge F(c)\ge F(Z_1)$, and
$F(Z_1-)\le W$ by the choice of $Z_1$. This gives $g(Z_2)-g(Z_1)\ge F(c)-W$, and therefore
\[
  s(u,u')\ge\int_{G(c)}^{F(c)}\bigl(F(c)-w\bigr)\,dw=\tfrac12\bigl(F(c)-G(c)\bigr)^2 .
\]

(b) By \eqref{eq:sign}, $\tau$ is the mean of $\sgn(U'-U)\sgn(V'-V)$. The pairs with $U<U'$ and those with $U>U'$ contribute the
same, and this gives the first formula. For the second one note that $V'$ is uniformly distributed and independent of $(U,V)$. So
$\EE(U\,1_{V'<V})=\EE(UV)$, and since the two copies can be exchanged,
\[
  \EE(U'\,1_{V'<V})=\EE(U\,1_{V<V'})=\EE\bigl(U(1-V)\bigr)=\tfrac12-\EE(UV).
\]
Hence $\EE\bigl((U-U')\,1_{V'<V}\bigr)=2\,\EE(UV)-\frac12$. Exchanging the copies again we see that
$\EE\bigl((U'-U)\,1_{V<V'}\bigr)$ has the same value. The sum of the two is
\[
  \EE\bigl((U'-U)\sgn(V'-V)\bigr)=4\,\EE(UV)-1=\tfrac13\rho .
\]
Again the pairs with $U<U'$ contribute one half, and the second formula follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
We have $\tau\ge0$ by Lemma~\ref{lem:kernel}. Let $d=1-\sqrt\tau$, and let $s^*(u,u')=1$ if $u'-u>d$, and $s^*(u,u')=0$ otherwise.
Then
\[
  \iint_\Delta s^*=\tfrac12(1-d)^2=\tfrac12\tau=\iint_\Delta s .
\]
Since $0\le s\le1$, the difference $s^*-s$ is nonnegative where $u'-u>d$ and nonpositive where $u'-u<d$. So
\begin{equation}\label{eq:bathtub}
  \iint_\Delta(u'-u)(s^*-s)=\iint_\Delta(u'-u-d)(s^*-s)\ge0,
\end{equation}
and
\[
  \rho\le6\iint_\Delta(u'-u)\,s^*=6\int_d^1z(1-z)\,dz=1-3d^2+2d^3=3\tau-2\tau^{3/2} .
\]

Suppose that equality holds for a pair with $0<\tau<1$. Then $0<d<1$, and \eqref{eq:bathtub} shows that $s=s^*$ almost everywhere on
$\Delta$. The triples $u_1<u_2<u_3$ in $(0,1)$ with $u_2-u_1<d$, $u_3-u_2<d$ and $u_3-u_1>d$ form a nonempty open set. So there is
such a triple with $s(u_1,u_2)=s(u_2,u_3)=0$ and $s(u_1,u_3)=1$. By Lemma~\ref{lem:kernel}(c) we get $F_{u_1}=F_{u_2}=F_{u_3}$ and
therefore $s(u_1,u_3)=0$, a contradiction. Hence \eqref{eq:bound} is strict for $0<\tau<1$.

It remains to show that for given $\tau$ there is a largest $\rho$. The variable $V$ is stochastically increasing in $U$ if and only
if $C(u,v)$ is a concave function of $u$ for every $v$, see \cite[p.~307]{MRG}. So the copulas with this property form a closed
set with respect to uniform convergence. The set of all copulas is compact, since copulas satisfy a common Lipschitz condition.
Moreover, $\rho=12\iint C(u,v)\,du\,dv-3$ and $\tau$ are continuous on it. For $\tau$, let $C_n$ converge uniformly to $C$, and let
$(U_n,V_n)$ have the copula $C_n$. Then $\EE\,C_n(U_n,V_n)-\EE\,C(U_n,V_n)$ tends to $0$, and $\EE\,C(U_n,V_n)$ tends to $\EE\,C(U,V)$,
because $(U_n,V_n)$ converges in distribution to $(U,V)$. So $\rho$ has a largest value on the compact set of all copulas with the
given $\tau$ for which $V$ is stochastically increasing in $U$. This set is not empty. It contains the ordinal sum of the
independence copula with weight $\sqrt{1-\tau}$ and of the copula of a pair with $U=V$, for which $\tau=1$, with weight
$1-\sqrt{1-\tau}$.
\end{proof}

\subsection*{Comparison with other bounds}

(i) If $C(u,v)\ge uv$ for all $u$ and $v$, then \eqref{eq:def} gives $\tau\ge4\,\EE(UV)-1=\frac13\rho$. So $\rho\le3\tau$ is true for all
pairs with positive quadrant dependence. For stochastically increasing pairs \eqref{eq:bound} is better.

(ii) For arbitrary pairs the largest $\rho$ for given $\tau$ was found by Schreyer, Paulin and Trutschnig
\cite[Theorems~3.6 and~5.1]{SPT}. It is attained by ordinal sums of copulas with $V=1-U$, for which $\tau=\rho=-1$. The weights are
$r,\dots,r,xr$ with $m\ge1$ weights $r$, where $0\le x\le1$ and $r=1/(m+x)$. By Lemma~\ref{lem:sum} we have
$1-\tau=2r^2(m+x^2)$ and $1-\rho=2r^3(m+x^3)$ for these, and
\[
  \tfrac34(1-\tau)^2-(1-\rho)=r^4\bigl(3(m+x^2)^2-2(m+x^3)(m+x)\bigr)=r^4\bigl(m^2-2mx(1-3x+x^2)+x^4\bigr)>0,
\]
because $2x(1-3x+x^2)\le2x(1-2x)\le\frac14$. So the largest $\rho$ for arbitrary pairs satisfies $1-\rho<\frac34(1-\tau)^2$ for
every $\tau<1$. By \eqref{eq:factor} it is larger than the bound \eqref{eq:bound} for every $\tau$ with $0\le\tau<1$.

(iii) Another bound follows from two recent results on Chatterjee's coefficient
$\xi=6\iint\PP(V\le v\mid U=u)^2\,du\,dv-2$. Rockel \cite[Theorem~1.1]{Rockel} proved that $\xi\le\tau$ if $V$ is stochastically
increasing in $U$, and Ansari and Rockel \cite[Theorem~1]{AR} determined the largest $\rho$ for given $\xi$. Together this gives
$\rho\le M(\tau)$, where $M$ is the increasing function on $[0,1]$ with
\[
  M\bigl(\tfrac12b^2-\tfrac15b^3\bigr)=b-\tfrac3{10}b^2\quad(0\le b\le1),\qquad
  M\bigl(1-c+\tfrac3{10}c^2\bigr)=1-\tfrac12c^2+\tfrac15c^3\quad(0\le c\le1).
\]
Our bound \eqref{eq:bound} is smaller than $M(\tau)$ for $0<\tau<1$. Indeed, for $\tau=1-c+\frac3{10}c^2$ we get from
\eqref{eq:factor}
\[
  M(\tau)-(3\tau-2\tau^{3/2})\ge\tfrac34(1-\tau)^2-\bigl(1-M(\tau)\bigr)=c^2\bigl(\tfrac14-\tfrac14c+\tfrac{27}{400}c^2\bigr)>0,
\]
because the discriminant $\frac1{16}-\frac{27}{400}$ is negative. For $\tau=\frac12b^2-\frac15b^3$ we use
$2\tau^{3/2}\ge3y\tau-y^3$, which holds for all $y\ge0$ since $2\tau^{3/2}-3y\tau+y^3=(\sqrt\tau-y)^2(2\sqrt\tau+y)$. With $y=\frac35b$
this gives
\[
  M(\tau)-(3\tau-2\tau^{3/2})\ge b\bigl(1-\tfrac95b+\tfrac{321}{250}b^2-\tfrac9{25}b^3\bigr)>0 .
\]
The polynomial in parentheses is decreasing, because the discriminant of its derivative is negative, and its value for $b=1$ is
$\frac{31}{250}$. Table~\ref{tab:bounds} contains some values.

\begin{table}[ht]
\centering
\begin{tabular}{ccccc}
\toprule
$\tau$ & conjecture \eqref{eq:HL} & Theorem~\ref{thm:bound} & $M(\tau)$ & arbitrary pairs\\
\midrule
$0.10$ & $0.1500$ & $0.2368$ & $0.4250$ & $0.5770$\\
$0.25$ & $0.3750$ & $0.5000$ & $0.6466$ & $0.7014$\\
$0.50$ & $0.7500$ & $0.7929$ & $0.8583$ & $0.8750$\\
$0.75$ & $0.9375$ & $0.9510$ & $0.9670$ & $0.9688$\\
$0.90$ & $0.9900$ & $0.9924$ & $0.9949$ & $0.9950$\\
\bottomrule
\end{tabular}
\caption{Upper bounds for $\rho$: the conjectured one, which is not true in general, the bound of Theorem~\ref{thm:bound}, the
bound $M(\tau)$, and the largest value for arbitrary pairs. The numbers are rounded.}
\label{tab:bounds}
\end{table}

\section{Larger violations and questions}\label{sec:questions}

The two squares in Figure~\ref{fig:example} play different roles in our first example. If both of them give away mass, the
violation is more than twice as large.

\begin{proposition}\label{prop:S}
For an integer $m\ge3$ let
\[
  S_m=\frac1{2m(m-1)}\begin{pmatrix}(m-1)(m-2)&m-2&1&0\\ m-2&0&0&1\\ 1&0&0&m-2\\ 0&1&m-2&(m-1)(m-2)\end{pmatrix}.
\]
The copula of $S_m$ is stochastically increasing, and
\begin{gather*}
  \tau=\frac12-\frac{m+1}{m^2(m-1)},\qquad\rho=\frac34-\frac3{4m^2}-\frac{3(m+1)}{m^3(m-1)},\\
  \rho-(2\tau-\tau^2)=\frac{m^4-6m^3-3m^2+20m+4}{4m^4(m-1)^2}.
\end{gather*}
This is positive for all $m\ge6$.
\end{proposition}

\begin{proof}
We multiply all masses by $2m(m-1)$. Then the row sums and the column sums are $(m-1)^2$, $m-1$, $m-1$, $(m-1)^2$. The numbers in
Lemma~\ref{lem:table}(c) are
\begin{align*}
  &\tfrac{m-2}{m-1},\quad\tfrac{m-2}{m-1},\quad\tfrac1{m-1},\quad0&&\text{for }j=1,\\
  &1-\tfrac1{(m-1)^2},\quad\tfrac{m-2}{m-1},\quad\tfrac1{m-1},\quad\tfrac1{(m-1)^2}&&\text{for }j=2,\\
  &1,\quad\tfrac{m-2}{m-1},\quad\tfrac1{m-1},\quad\tfrac1{m-1}&&\text{for }j=3.
\end{align*}
They do not increase, since $m\ge3$. The matrix is symmetric. Let $a=(m-1)(m-2)$ and $b=m-2$. Then
\begin{gather*}
  4m^2(m-1)^2K=a(a+2b+2)+2b(a+2b+1)+2(a+b+1),\\
  4m^2(m-1)^2D=2b(b+1)+2(b+2).
\end{gather*}
The difference of the right sides is $a^2+4a(b+1)+2(b^2-1)=(m-1)(m^3-m^2-2m-2)$, so
\[
  \tau=\frac{m^3-m^2-2m-2}{2m^2(m-1)}=\frac12-\frac{m+1}{m^2(m-1)} .
\]
The midpoints of the four intervals are $\frac12-\frac{m+1}{4m}$, $\frac12-\frac1{4m}$, $\frac12+\frac1{4m}$ and
$\frac12+\frac{m+1}{4m}$. Since $\rho=12\,\EE\bigl((U-\frac12)(V-\frac12)\bigr)$, we get
\[
  \rho=\frac{12}{2m(m-1)\cdot16m^2}\bigl(2a(m+1)^2+4b(m+1)-4(m+1)\bigr)=\frac{3(m+1)\bigl(m(m-1)^2-4\bigr)}{4m^3(m-1)},
\]
and this is the value in the proposition. The third formula follows from $\rho-(2\tau-\tau^2)=(1-\tau)^2-(1-\rho)$. Its numerator is
$16$ for $m=6$, and for $m\ge7$ it is larger than $m^2\bigl(m(m-6)-3\bigr)>0$.
\end{proof}

For $m=6$ the entries of $60\,S_6$ are only $0$, $1$, $4$ and $20$, and we have $\tau=\frac{83}{180}$, $\rho=\frac{511}{720}$ and
$\rho-(2\tau-\tau^2)=\frac1{8100}$. The violation is largest for $m=9$, where $\tau=\frac{157}{324}$, $\rho=\frac{715}{972}$ and
$\rho-(2\tau-\tau^2)=\frac{133}{104976}=0.00126\dots$. If we use $S_9$ instead of $P_1$ in the proof of
Theorem~\ref{thm:main}(d), then $\alpha=\frac{167}{324}$, $\varepsilon=\frac{133}{27889}$, and $n\ge32$ is enough. So
\eqref{eq:last} fails for every $\tau$ in $[0.984,1)$.

For $S_9$ the quotient $(1-\rho)/(1-\tau)^2$ is $1-\frac{133}{27889}=0.99523\dots$. With linear programs we found tables with more
rows for which it is smaller. The file \file{examples.json} contains a table with $15$ rows and $15$ columns whose copula is
stochastically increasing, with $\tau=0.64502\dots$ and
\begin{equation}\label{eq:large}
  1-\rho<0.9906\,(1-\tau)^2 .
\end{equation}

\begin{question}
Let $\kappa$ be the infimum of $(1-\rho)/(1-\tau)^2$ over all stochastically increasing pairs with $\tau<1$. By \eqref{eq:factor} and
\eqref{eq:large} we have $\frac34\le\kappa<0.9906$. What is $\kappa$?
\end{question}

This constant also describes what happens near $\tau=1$. Let $R(\tau)$ be the largest $\rho$ of a stochastically increasing pair with
given $\tau$, which exists for the same reason as in the proof of Theorem~\ref{thm:bound}. Then $(1-R(\tau))/(1-\tau)^2$ tends to
$\kappa$ for $\tau\to1$. It is at least $\kappa$ by definition. On the other hand, take the ordinal sums in the proof of
Theorem~\ref{thm:main}(d) with any stochastically increasing pair instead of $P_1$, and let $q$ be the quotient
$(1-\rho)/(1-\tau)^2$ of this pair. The ordinal sums reach every $\tau$ that is close enough to $1$, and their quotient is
$qQ/(Q-nx(1-x)^2)$. This tends to $q$ for $n\to\infty$, uniformly in $x$, and we can choose $q$ as close to $\kappa$ as we like.

\begin{question}
For which $\tau$ is $\rho\le2\tau-\tau^2$ true for all stochastically increasing pairs? In particular, is it true for all small
$\tau$?
\end{question}

Theorem~\ref{thm:main} shows that it is false immediately to the left of $\frac12,\frac23,\frac34,\dots$ and near $1$. Fredricks and
Nelsen \cite{FN} gave conditions under which $\rho/\tau$ tends to $\frac32$ when a pair approaches independence.

\begin{question}
Is \eqref{eq:last} true for pairs with positive likelihood ratio dependence? This is a stronger condition of Lehmann
\cite{Lehmann}, which for tables says that $p_{ij}p_{kl}\ge p_{il}p_{kj}$ whenever $i<k$ and $j<l$.
\end{question}

The tables $P_1$, $P_2$ and $S_m$ do not satisfy it, because of their zeros. A local search among tables with this property and with at
most $8$ rows led only to two equal squares, where \eqref{eq:last} is an equality. Under the stronger assumption of total
positivity of order three the answer is yes: Eriksson \cite[Theorem 2]{ErA} found the convex hull of the points $(\tau,\rho)$ in this
case, and all its points satisfy \eqref{eq:last}.

\begin{question}
What is the largest $\rho$ for given $\tau$ if we assume only that $V$ is stochastically increasing in $U$?
\end{question}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files, together with the file \file{examples.json}, which contains the tables $P_1$,
$P_2$, $S_9$ and the table with $15$ rows. They are written in Python, need no other packages, and run for less than a minute
each. The proofs do not use them. Only \eqref{eq:large} rests on a computation, with whole numbers.

The program \file{verify.py} uses the formulas of Section~\ref{sec:tables} and exact fractions. It checks the four tables cell by
cell, Lemma~\ref{lem:sum} for random tables, Lemma~\ref{lem:family} for $3040$ pairs $(h,t)$, tables from the proofs of
Theorem~\ref{thm:main}(c) and (d) with up to $243$ rows, Proposition~\ref{prop:S} for $m\le60$, and Theorem~\ref{thm:bound} with
Lemma~\ref{lem:kernel} for $4000$ random tables in which $V$ is stochastically increasing in $U$.

The program \file{second\_check.py} shares no code with the first one. It writes the four tables on grids of equal squares, computes
the distribution function $C$, and works with the definitions \eqref{eq:def} and with the concavity of $C$ in each variable. For
$400$ values of $\tau$ between $0.993$ and $0.99999$ it finds the ordinal sum in the proof of Theorem~\ref{thm:main}(d). It tests
Theorem~\ref{thm:bound} for $6000$ random copulas of another kind, and it computes Table~\ref{tab:bounds}.

The same program contains the calculation for the copula of the preprint \cite{H2}. This copula is
$C(u,v)=\exp\bigl(-\ell(-\log u,-\log v)\bigr)$ with
\begin{gather*}
  \ell(x,y)=\Bigl((x^a+y^a)\,A\Bigl(\frac{x^a}{x^a+y^a}\Bigr)\Bigr)^{1/a},\\
  A(t)=(1-p)(1-t)+(1-q)t+\bigl((p(1-t))^r+(qt)^r\bigr)^{1/r}.
\end{gather*}
Since $\ell(sx,sy)=s\,\ell(x,y)$, it satisfies $C(u^s,v^s)=C(u,v)^s$, as we said in the introduction. With $B(w)=\ell(w,1-w)$ we have
\cite[Section~2]{MT}
\[
  \tau=\int_0^1\frac{w(1-w)}{B(w)}\,dB'(w),\qquad\rho=12\int_0^1\frac{dw}{(1+B(w))^2}-3 .
\]
We took $p=0.5$, $q=0.6$ and $r=1.5$. The preprint has $5$ in place of $0.5$, which must be a misprint because $p$ lies between
$0$ and $1$. For $a=38.4879$ these formulas give $\tau=0.978360$ and $\rho=0.999303$, while $2\tau-\tau^2=0.999532$. The
approximation of this copula by a table with $500$ rows of equal length has $\tau=0.978097$ and $\rho=0.999295$, and it satisfies
\eqref{eq:last} as well.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{AR}
J. Ansari and M. Rockel, The exact region and an inequality between Chatterjee's and Spearman's rank correlations, \emph{J.
Multivariate Anal.} \textbf{214} (2026), 105630. \href{https://arxiv.org/abs/2506.15897}{arXiv:2506.15897}.

\bibitem{CG}
P. Cap\'era\`a and C. Genest, Spearman's $\rho$ is larger than Kendall's $\tau$ for positively dependent random variables,
\emph{J. Nonparametr. Statist.} \textbf{2} (1993), 183-194.
\href{https://doi.org/10.1080/10485259308832551}{doi:10.1080/10485259308832551}.

\bibitem{Daniels}
H. E. Daniels, Rank correlation and population models, \emph{J. Roy. Statist. Soc. Ser. B} \textbf{12} (1950), 171-181.
\href{https://doi.org/10.1111/j.2517-6161.1950.tb00054.x}{doi:10.1111/j.2517-6161.1950.tb00054.x}.

\bibitem{DurbinStuart}
J. Durbin and A. Stuart, Inversions and rank correlation coefficients, \emph{J. Roy. Statist. Soc. Ser. B} \textbf{13} (1951),
303-309. \href{https://doi.org/10.1111/j.2517-6161.1951.tb00095.x}{doi:10.1111/j.2517-6161.1951.tb00095.x}.

\bibitem{ErA}
L. Eriksson, Rank concordance under total positivity, preprint, AIRR.SCIENCE, ARR-2026-35CQK8SY2H8S5V74, version 1, 21 December
2026. \url{https://airr.science/papers/ARR-2026-35CQK8SY2H8S5V74/}.

\bibitem{ErB}
L. Eriksson, The rank region of bivariate extreme value copulas, preprint, AIRR.SCIENCE, ARR-2026-3M6MPJACXJ9Y9SA7, version 1,
21 December 2026. \url{https://airr.science/papers/ARR-2026-3M6MPJACXJ9Y9SA7/}.

\bibitem{FN}
G. A. Fredricks and R. B. Nelsen, On the relationship between Spearman's rho and Kendall's tau for pairs of continuous random
variables, \emph{J. Statist. Plann. Inference} \textbf{137} (2007), 2143-2150.
\href{https://doi.org/10.1016/j.jspi.2006.06.045}{doi:10.1016/j.jspi.2006.06.045}.

\bibitem{H1}
W. H\"urlimann, Hutchinson-Lai's conjecture for bivariate extreme value copulas, \emph{Statist. Probab. Lett.} \textbf{61}
(2003), 191-198. \href{https://doi.org/10.1016/S0167-7152(02)00349-8}{doi:10.1016/S0167-7152(02)00349-8}.

\bibitem{H2}
W. H\"urlimann, Properties and measures of dependence for the Archimax copula, preprint, 21 February 2004.
\href{https://papers.ssrn.com/sol3/papers.cfm?abstract_id=3177546}{SSRN 3177546}.

\bibitem{H3}
W. H\"urlimann, Properties and measures on dependence for the Archimax copula, \emph{Adv. Appl. Stat.} \textbf{5} (2005),
125-143. Summary: \href{https://zbmath.org/5071069}{Zbl 1098.62067}.

\bibitem{HL}
T. P. Hutchinson and C. D. Lai, \emph{Continuous Bivariate Distributions, Emphasising Applications}, Rumsby Scientific,
Adelaide, 1990.

\bibitem{KLMS}
D. Kokol Bukov\v{s}ek, P. Lazi\'c, B. Moj\v{s}kerc, and N. Stopar, The exact region determined by Spearman's footrule, Gini's gamma
and Kendall's tau, \emph{J. Comput. Appl. Math.} \textbf{486} (2026), 117639. Quoted from the preprint
\href{https://arxiv.org/abs/2601.07993}{arXiv:2601.07993}.

\bibitem{Lehmann}
E. L. Lehmann, Some concepts of dependence, \emph{Ann. Math. Statist.} \textbf{37} (1966), 1137-1153.
\href{https://doi.org/10.1214/aoms/1177699260}{doi:10.1214/aoms/1177699260}.

\bibitem{MZ}
H. Ma and W. Zhang, Counterexamples to Schreyer, Paulin and Trutschnig's upper bound for extreme-value copulas, preprint, 24
December 2026. \href{https://doi.org/10.5281/zenodo.25600983}{doi:10.5281/zenodo.25600983}.

\bibitem{MT}
T. Mroz and W. Trutschnig, A sharp inequality for Kendall's $\tau$ and Spearman's $\rho$ of extreme-value copulas, preprint, 2018.
\href{https://arxiv.org/abs/1811.02256}{arXiv:1811.02256}.

\bibitem{MRG}
P. Munroe, T. Ransford, and C. Genest, Un contre-exemple \`a une conjecture de Hutchinson et Lai, \emph{C. R. Math. Acad. Sci.
Paris} \textbf{348} (2010), 305-310.
\href{https://doi.org/10.1016/j.crma.2010.01.026}{doi:10.1016/j.crma.2010.01.026}.

\bibitem{Nelsen}
R. B. Nelsen, \emph{An Introduction to Copulas}, Lecture Notes in Statistics 139, Springer, New York, 1999.

\bibitem{Rockel}
M. Rockel, Kendall and Spearman bounds for Chatterjee's rank correlation under positive dependence, preprint, 2026.
\href{https://arxiv.org/abs/2606.22074}{arXiv:2606.22074}.

\bibitem{SPT}
M. Schreyer, R. Paulin, and W. Trutschnig, On the exact region determined by Kendall's $\tau$ and Spearman's $\rho$, \emph{J. R.
Stat. Soc. Ser. B. Stat. Methodol.} \textbf{79} (2017), 613-633. \href{https://arxiv.org/abs/1502.04620}{arXiv:1502.04620}.

\bibitem{Tru}
The Omega Institute, \emph{trureturing}, project on GitHub, issue 38191, 2 December 2026, with a formal proof in pull request 38309.
\url{https://github.com/the-omega-institute/trureturing/issues/38191}.

\end{thebibliography}
\end{document}